\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage[hidelinks]{hyperref}
\usepackage{natbib}
\usepackage{microtype}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\theoremstyle{plain}

\theoremstyle{definition}

\theoremstyle{remark}

\title{Exact expected speedup for greedy parallel scheduling on finite
groups}
\author{Daniel Fook Hao Tan\\[2pt]
Ronin Institute for Independent Scholarship 2.0, Sacramento, California,
US \\
\href{mailto:daniel.tan@ronininstitute.org}{daniel.tan@ronininstitute.org}}
\date{30 December 2026}

\begin{document}

\maketitle

\begin{abstract}
Let \(G\) be a finite non-abelian group and let an input word consist of
independent, uniformly distributed elements of \(G\). A greedy scheduler
partitions the word into maximal consecutive blocks of pairwise
commuting letters, each assigned one idealized execution round. We
define the asymptotic speedup \(S(G)\) as the limit of word length
divided by expected round count. An absorbing Markov chain on
centralizer intersections and an associated chain on block starts give
an exact rational formula. We prove that the latter chain has stationary
support precisely \(G \setminus Z(G)\). With \(c(G)\) the commuting
probability and \(z(G) = |Z(G)|/|G|\), we establish
\(1 < S(G) \leq \min\{2, (1 - z(G))/(1 - c(G))\}\), with equality in the
second bound exactly when every noncentral element has an abelian
centralizer (an AC-group). The scheduler is optimal within the
contiguous model, and the process is invariant under isoclinism. A
central limit theorem for the round count follows from established
transducer theory. We derive closed forms for all non-abelian dihedral
groups, give exact examples including \(S(S_4) = 5566/4629\), and relate
the ceiling \(S(G) = 2\) to Gustafson's \(c(G) = 5/8\) extremum. The
speedup measures the compatibility that the scheduler exploits
sequentially, rather than static commuting probability or globally
optimal parallelism.
\end{abstract}


\medskip

\hypertarget{introduction-and-related-work}{%
\section{1. Introduction and related
work}\label{introduction-and-related-work}}

Parallel scheduling of algebraic operations is constrained by which
operations may safely be reordered. We study a particular, deliberately
restricted policy: only consecutive letters may be grouped, all letters
in a group must pairwise commute, and each round has unit cost,
independent of its size. This is an idealized count of rounds, not an
implementation-level guarantee of parallel wall-clock speedup. Algebraic
commutativity alone does not eliminate memory conflicts, dependencies,
hardware overhead or finite processor capacity.

The underlying algorithm is a specialization of conflict-aware Next-Fit
bin packing. McCloskey and Shankar \citep{mccloskey2005} define a
conflict-aware Naive Next Fit that maintains one active bin and admits
an item only when it is compatible with every current item. Stripped of
capacity and read with noncommutation as incompatibility, this is our
scheduler. The closest prior probabilistic analysis is Stadje
\citep{stadje1990}, who studies an IID input sequence partitioned
greedily into maximal admissible blocks and analyzes the state of the
current block together with a Markov chain on the first elements of
blocks. The two chains in Sections 3 and 4 below sit in this tradition.
The novelty is not the scheduling rule or the Markov machinery but the
exact finite-group invariants that flow from them.

The classical commuting probability of a finite group was studied by
Gustafson \citep{gustafson1973}, who established the identity
\(c(G) = k(G)/|G|\) (where \(k(G)\) is the number of conjugacy classes)
and the sharp \(5/8\) upper bound for non-abelian groups. Browning
\citep{browning2023} proved that the set of finite-group commuting
probabilities, with zero adjoined, is closed, resolving a conjecture of
Joseph. This is not a classification of all limit points. Sharma and
Singh \citep{sharma2020} explore higher commuting probabilities and
simultaneous conjugacy classes of commuting tuples via centralizers.
These are static probabilities. In the present scheduler the first
incompatible letter is reused at the beginning of the next block,
biasing the distribution of block starts.

Trace monoids \citep{krob2003, diekert1995} are a related formalism for
concurrency. Cartier--Foata height measures the number of layers for a
trace with its prescribed dependence relation. Krob, Mairesse and Michos
\citep{krob2003} establish rationality of a bivariate length--height
series and algebraicity of certain asymptotic averages under
uniform-trace distributions. Uniform traces are not uniform input words,
and standard trace independence is irreflexive, whereas identical
letters commute in our model and may share a round. We therefore do not
identify their invariant or algebraicity result with our speedup, nor
claim a numerical comparison to trace height without aligning both
models. The noncentral commuting graph of an AC-group is a disjoint
union of cliques \citep{dutta2017}.

The commuting graph has an isoclinism-invariant structure. Arvind,
Cameron, Ma and Maslova \citep{arvind2026} show that the commuting graph
of a finite group is obtained by replacing vertices of a commutation
graph on \(G/Z(G)\) with equally sized complete graphs, and that this
construction is preserved under isoclinism (Pezzott--Nakaoka). The
isoclinism invariance of \(S(G)\) in Section 5.4 is a corollary of that
structural fact.

\hypertarget{model-and-notation}{%
\section{2. Model and notation}\label{model-and-notation}}

Let \(N = |G|\), \(C(g) = \{h \in G : gh = hg\}\), \(Z = Z(G)\),
\(z = |Z|/N\), and let \(k(G)\) be the number of conjugacy classes. Set
\[
c = c(G) = \frac{|\{(g,h) : gh = hg\}|}{N^2} = \frac{k(G)}{N}.
\] Write \(R_n\) for the number of greedy blocks in the first
\(n \geq 1\) letters of an infinite IID uniform sequence. A block is
extended exactly when its next letter commutes with every letter already
in the block. Otherwise that letter begins the next block. Define \[
S(G) = \lim_{n \to \infty} \frac{n}{\mathbb{E} R_n},
\] whose existence is proved below. It also equals the almost-sure limit
of \(n/R_n\). We distinguish the ratio of expectations from the
finite-sample expectation of a ratio.

The greedy scheduler is optimal within the contiguous model. Block
admissibility is hereditary, so extending the first block to the longest
commuting prefix of the remaining suffix cannot increase the number of
blocks required for that suffix. An inductive argument on word length
then shows that greedy minimizes \(R_n\) over all partitions of a finite
word into contiguous commuting blocks. \(S(G)\) is therefore the
asymptotic speedup of optimal contiguous scheduling, not merely the
performance of a greedy heuristic. This claim says nothing about optimal
scheduling with arbitrary reordering, which is strictly stronger.

For each current block, the admissible set is the intersection of the
centralizers of its letters. Let \(\mathcal{X}\) be the finite family of
intersections reachable during a single block, including \(G\) (the
state after a central letter). It is closed under admissible updates: if
\(X \in \mathcal{X}\) and \(w \in X\), then
\(X \cap C(w) \in \mathcal{X}\). It need not be the full lattice of
arbitrary centralizer intersections.

\hypertarget{a-markov-chain-on-admissible-sets}{%
\subsection{2.1. A Markov chain on admissible
sets}\label{a-markov-chain-on-admissible-sets}}

After a letter has been processed, let \(X\) be the current admissible
set. For a fresh letter \(w\), assign reward
\(B(X, w) = \mathbf{1}_{w \notin X}\), recording whether a boundary is
created. The next state is \[
T(X, w) = \begin{cases}
X \cap C(w), & w \in X, \\
C(w), & w \notin X.
\end{cases}
\] This is a finite Markov chain, with kernel
\(K(X, Y) = N^{-1} |\{w : T(X, w) = Y\}|\). Its conditional boundary
rate is \(r(X) = 1 - |X|/N\).

\textbf{Lemma 1 (two proper subgroups).} \emph{A group is not the union
of two proper subgroups.} Indeed, if neither subgroup contains the
other, take one element in each outside the other. Their product lies in
neither. If one contains the other, the union is plainly proper.

\textbf{Lemma 2 (one recurrent class).} \emph{The proper reachable
admissible sets form a single irreducible class. \(G\) is transient.}

\emph{Proof.} From any proper \(X\), choosing \(w \notin X\) resets to
\(C(w)\), with \(w \notin Z\). For any noncentral \(g, h\), Lemma 1
provides a letter \(v \notin C(g) \cup C(h)\). The three states
\(C(g), C(v), C(h)\) are connected by two reset transitions of positive
probability. Every proper reachable intersection is reached from some
\(C(g)\) with \(g\) noncentral by compatible extensions, with central
letters in the initial block omitted. No proper state can return to
\(G\), and \(G\) is left with positive probability on each draw.
\(\blacksquare\)

The unique stationary distribution of \(K\), denoted \(\pi\), is
rational by uniqueness of the solution to a finite rational linear
system. Its mean boundary rate \[
\rho = \sum_{X \in \mathcal{X}} \pi(X) r(X)
\] is positive. The finite-state ergodic theorem \citep[Section
1.10]{norris1997} gives the Ces`aro limit of expected boundary rewards
as \(\rho\), hence \(\mathbb{E} R_n / n \to \rho\). For the almost-sure
statement, apply the same theorem to the augmented chain \((X, w)\) of
state and fresh letter on its unique recurrent class, with reward
\(B(X, w)\). Thus \(R_n / n \to \rho\) almost surely. Consequently \[
S(G) = 1/\rho \in \mathbb{Q}.
\]

\hypertarget{central-limit-theorem}{%
\subsection{2.2. Central limit theorem}\label{central-limit-theorem}}

The chain \(K\) is a deterministic finite-state transducer with binary
output \(r(X, g) = \mathbf{1}_{g \notin X}\) on uniformly random input.
Heuberger, Kropf and Wagner \citep{heuberger2015} establish asymptotic
linear mean, variance and distributional results for such outputs.
Specializing their framework to our transducer gives \[
\frac{R_n - n/S(G)}{\sqrt{n}} \xrightarrow{d} \mathcal{N}(0, \sigma_G^2),
\] with \(\sigma_G^2 > 0\) by their nondegeneracy criterion, since the
recurrent transducer has both accepting and rejecting transitions and
its binary output is nonconstant. The finite variance \(\sigma_G^2\) is
rational and computable from the same linear system.

\hypertarget{expected-block-length}{%
\section{3. Expected block length}\label{expected-block-length}}

For each \(X \in \mathcal{X}\), let \(L_X\) be the mean number of
additional accepted letters before the first rejection from state \(X\).
By conditioning on the next draw, \[
L_X = \frac{1}{N} \sum_{w \in X} (1 + L_{X \cap C(w)}).
\] Define the substochastic matrix \(A\) and column \(b\) by \[
A_{XY} = \frac{1}{N} |\{w \in X : X \cap C(w) = Y\}|, \qquad b_X = |X|/N.
\] Then \((I - A) L = b\). In particular \(e(g) = 1 + L_{C(g)}\) is the
expected length of a block that starts with \(g\). Conjugation preserves
the recurrence, so \(e\) is a class function.

\emph{Invertibility.} Every proper admissible set is contained in the
proper centralizer of a noncentral letter. Its size is at most \(N/2\)
by Lagrange's theorem. Thus survival from a proper state for \(m\)
further draws has probability at most \(2^{-m}\). From \(G\), the first
noncentral draw occurs after a geometric waiting time with positive
success probability, and the proper-state bound applies thereafter.
Therefore all expected absorption times are finite, \(A^m \to 0\), the
convergent series \(\sum_{j \geq 0} A^j = (I - A)^{-1}\) exists, and the
solution is unique and rational.

\hypertarget{distribution-of-block-starts}{%
\section{4. Distribution of block
starts}\label{distribution-of-block-starts}}

The rejected letter is not discarded. It is the next block's first
letter. Let \(p_X(h)\) be the probability that the rejecting letter is
\(h\), conditional on state \(X\). Then \[
p_X(h) = \frac{1}{N} \mathbf{1}_{h \notin X} + \frac{1}{N} \sum_{w \in X} p_{X \cap C(w)}(h).
\] The transition matrix \(P\) on block starts is
\(P_{gh} = p_{C(g)}(h)\). The preceding invertibility argument proves
that every row sums to one and every entry is rational.

\textbf{Lemma 3 (center-skipping).} \emph{The chain \(P\) has a unique
stationary distribution \(\mu\), and \(\mu(g) = 0\) if and only if
\(g \in Z\).}

\emph{Proof.} A central letter belongs to every admissible set and
cannot be rejected. Thus \(P_{gz} = 0\) for all \(g \in G, z \in Z\). A
block starting with a central letter still terminates almost surely by
Section 3, and its next start is noncentral. On \(G \setminus Z\),
whenever \(g, h\) do not commute, a direct rejection on the very next
draw has probability \(1/N\), so \(P_{gh} \geq 1/N\). Lemma 1 supplies a
two-hop noncommutation path between any noncentral \(g, h\). This
restricted chain is irreducible, so its unique stationary law is
strictly positive on every noncentral state. Its extension by zero to
\(Z\) is the unique stationary law on \(G\). \(\blacksquare\)

\textbf{Theorem 4 (exact formula).} \[
S(G) = \sum_{g \in G} \mu(g) e(g).
\]

\emph{Proof.} Start a block with stationary start law \(\mu\). Let
\(\eta\) be the row distribution of its initial state \(C(g)\), and
\(\nu = \eta (I - A)^{-1}\). The coordinate \(\nu_X\) is the expected
number of visits to \(X\) within that block, one visit for each accepted
letter including the initial one. Therefore
\(\sum_X \nu_X = \sum_g \mu(g) e(g) =: M\). Write \(K = A + D\), where
\(D_{XY}\) is the probability of a rejection from \(X\) resetting to
\(Y\). By occupation counting, \(\nu A = \nu - \eta\), and
\(\nu D = \eta\) because the next block has start law \(\mu P = \mu\).
Hence \(\nu K = \nu\), and \(\pi = \nu / M\) by uniqueness. Exactly one
rejection occurs at the end of a block almost surely, so
\(\sum_X \nu_X r(X) = 1\). Thus \(\rho = 1/M\), proving the claim.
\(\blacksquare\)

\emph{Computability.} The two systems give an exact rational algorithm
whose size is polynomial in \(N\) and the number of enumerated states
\(m = |\mathcal{X}|\). Rational bit complexity is also polynomial in the
expanded matrix input. Consider, for odd prime \(p\), the extraspecial
group of order \(p^{2d+1}\) obtained from a \(2d\)-dimensional
symplectic vector space \(V\) over \(\mathbb{F}_p\) and a
one-dimensional central coordinate, with commutator given by the
symplectic form. Pairwise commuting letters project to mutually
orthogonal vectors. For each Lagrangian subspace \(U\), a lifted basis
produces an admissible set which is the preimage of \(U^\perp = U\). The
graphs of all symmetric \(d \times d\) matrices relative to a fixed
symplectic splitting are distinct Lagrangians, giving at least
\(p^{d(d+1)/2}\) reachable states. For fixed \(p\), this grows
superpolynomially in \(N = p^{2d+1}\). The chain on admissible sets is
an alternative one-system exact algorithm.

\hypertarget{structural-bounds}{%
\section{5. Structural bounds}\label{structural-bounds}}

\hypertarget{deletion-of-central-letters}{%
\subsection{5.1. Deletion of central
letters}\label{deletion-of-central-letters}}

All central letters are compatible with every current block and change
no admissible set. Deleting them preserves every internal boundary
between noncentral letters. A word consisting entirely of central
letters has one round if nonempty, whereas its filtered word is empty.
This is the only possible discrepancy in round count. For IID uniform
\(G\)-letters, the reduced sequence is IID uniform on
\(H = G \setminus Z\), and its asymptotic density in the original
sequence is \(1 - z\).

\hypertarget{sharp-ac-group-bound}{%
\subsection{5.2. Sharp AC-group bound}\label{sharp-ac-group-bound}}

\textbf{Theorem 5.} \emph{For every finite non-abelian group,} \[
S(G) \leq \frac{1 - z}{1 - c},
\] \emph{with equality if and only if \(G\) is an AC-group (the
centralizer of every noncentral element is abelian).}

\emph{Proof.} In the reduced sequence on \(H\), let \(q\) be the
probability that consecutive letters fail to commute. Every noncommuting
pair lies in \(H^2\), so \[
q = \frac{1 - c}{(1 - z)^2}.
\] An adjacent noncommuting pair necessarily causes a boundary,
regardless of earlier letters. By the strong law for adjacent pairs
(apply the IID law separately to even and odd pair positions), the
boundary rate on the reduced sequence is at least \(q\). Restoring
central letters multiplies that rate by \(1 - z\). Reciprocation proves
the bound.

For an AC-group, commutation on \(H\) is reflexive, symmetric and
transitive: if \(a, b, c \in H\) with \(a\) and \(c\) both commuting
with \(b\), they both belong to the abelian \(C(b)\), hence commute with
each other. Conversely, transitivity on \(H\) makes every \(C(b)\),
\(b \in H\), abelian, since its noncentral members pairwise commute and
central members commute with all letters. In the transitive case a
greedy block is precisely a maximal run of a single commutation class.
Every boundary is an adjacent noncommutation, giving equality.

If \(G\) is not AC, there exist \(a, b, c \in H\) with \(ab = ba\),
\(bc = cb\), but \(ac \neq ca\). Choose \(d \in H\) not commuting with
\(a\) (one can take \(d = c\)). In any occurrence of the four-letter
pattern \(d, a, b, c\) in the reduced word, \(a\) must begin a new
block, \(b\) joins it, and \(c\) must begin another block even though it
commutes with \(b\). Hence the pattern forces a boundary in addition to
adjacent noncommutations, irrespective of earlier history. Disjoint
consecutive windows of length four have positive probability
\(|H|^{-4}\) of equalling this pattern, so these extra boundaries have
positive asymptotic density at least \(1 / (4 |H|^4)\) per reduced
letter. The inequality is strict. \(\blacksquare\)

In particular the earlier coarse bound \(1 / (1 - c)\) also holds. The
stronger factor \(1 - z\) is strictly smaller for finite groups.

\hypertarget{a-universal-upper-bound}{%
\subsection{5.3. A universal upper
bound}\label{a-universal-upper-bound}}

\textbf{Theorem 6.} \(1 < S(G) \leq 2\).

\emph{Proof.} By Lemma 3, stationary blocks start at \(g \notin Z\).
Every admissible set thereafter is contained in the proper subgroup
\(C(g)\), with \(|C(g)| \leq N/2\). Thus the length \(X\) of such a
block satisfies \[
\Pr(X \geq k \mid g) \leq 2^{-(k-1)}, \qquad k \geq 1,
\] and \(e(g) \leq 2\). Also \(e(g) \geq 1 + 1/N > 1\) since the second
draw can be the identity. Average under \(\mu\) and use Theorem 4.
\(\blacksquare\)

The upper bound is attained, for example, by \(D_4, Q_8\). The bound can
also be read from the chain \(K\): all stationary states have acceptance
probability at most \(1/2\), while every state accepts the identity, so
\(1/2 \leq \rho \leq 1 - 1/N\).

Equality \(S(G) = 2\) holds precisely when \(G/Z \cong C_2 \times C_2\).
To see this, at equality every noncentral \(g\) has \(e(g) = 2\) by
positivity of \(\mu\), so \(C(g)\) has index two. If any two members of
\(C(g)\) fail to commute, the probability of three accepted letters is
strictly less than \(1/4\), lowering \(e(g)\). Hence \(G\) is AC. For
noncommuting \(a, b\), AC implies \(C(a) \cap C(b) = Z\) (a noncentral
member of both would imply that \(a, b\) commute). The two distinct
index-two subgroups have intersection of index four. A group of order
four that is cyclic as a central quotient would imply \(G\) abelian, so
the quotient is the Klein four group. Conversely such a quotient makes
every noncentral centralizer index two and abelian, and Theorem 5 gives
speedup two.

The extremum condition \(G/Z \cong C_2 \times C_2\) also characterizes
equality in Gustafson's classical bound \(c(G) \leq 5/8\) for
non-abelian \(G\) \citep{gustafson1973}. Combining the two, \[
S(G) = 2 \iff c(G) = \tfrac{5}{8}.
\] The extremizers (including \(D_4, Q_8\), and more generally groups
whose central quotient is Klein four) are classical.

\hypertarget{isoclinism-invariance}{%
\subsection{5.4. Isoclinism invariance}\label{isoclinism-invariance}}

Recall Hall's isoclinism \citep{hall1940}: there are compatible
isomorphisms \(G/Z(G) \to G'/Z(G')\) and \([G, G] \to [G', G']\)
intertwining the commutator maps. Compatibility implies that two central
cosets commute in the sense of having commuting representatives
precisely when their images do. This condition is independent of
representatives. Uniform sampling of group elements projects to uniform
independent sampling of cosets. Coupling the two sequences via the
quotient isomorphism therefore preserves every pairwise commutation
decision and every block boundary, simultaneously for every prefix.
Hence both finite-word round-count laws and \(S\) are invariant under
isoclinism. The underlying structural fact that the commuting graph of a
finite group is isoclinism-invariant is credited to Pezzott--Nakaoka and
surveyed in \citep{arvind2026}.

For any finite abelian group \(B\), projection \(G \times B \to G\)
likewise preserves commutation and uniformity: \(S(G \times B) = S(G)\).
This does not mean that deleting central letters without resampling
preserves speedup. It preserves boundaries but decreases the number of
processed operations.

\hypertarget{exact-values-and-families}{%
\section{6. Exact values and families}\label{exact-values-and-families}}

\hypertarget{the-symmetric-group-s_3}{%
\subsection{\texorpdfstring{6.1. The symmetric group
\(S_3\)}{6.1. The symmetric group S\_3}}\label{the-symmetric-group-s_3}}

Its five reachable admissible sets are \(G\), the three centralizers of
transpositions (order two), and the alternating subgroup (order three).
Solving gives \(L_G = 19/10\), \(L_{C(t)} = 1/2\) for transpositions,
and \(L_{C(u)} = 1\) for 3-cycles. Thus \(e(1) = 29/10\),
\(e(t) = 3/2\), \(e(u) = 2\).

The invariant start weights are \(\mu(1) = 0\), \(\mu(t) = 2/9\) for
each of three transpositions, and \(\mu(u) = 1/6\) for each of two
3-cycles. Theorem 4 gives \[
S(S_3) = 3 \cdot \tfrac{2}{9} \cdot \tfrac{3}{2} + 2 \cdot \tfrac{1}{6} \cdot 2 = \tfrac{5}{3}.
\] Alternatively, \(S_3\) is AC, so Theorem 5 gives
\((1 - 1/6)/(1 - 1/2) = 5/3\).

\hypertarget{table}{%
\subsection{6.2. Table}\label{table}}

Here \(D_n\) denotes the dihedral group of order \(2n\).

\begin{longtable}[]{@{}lrrrrrl@{}}
\toprule\noalign{}
Group & Order & Center size & \(k(G)\) & \(c(G)\) & \(S(G)\) & AC? \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(S_3\) & 6 & 1 & 3 & \(1/2\) & \(5/3\) & Yes \\
\(D_4\) & 8 & 2 & 5 & \(5/8\) & \(2\) & Yes \\
\(Q_8\) & 8 & 2 & 5 & \(5/8\) & \(2\) & Yes \\
\(D_5\) & 10 & 1 & 4 & \(2/5\) & \(3/2\) & Yes \\
\(A_4\) & 12 & 1 & 4 & \(1/3\) & \(11/8\) & Yes \\
\(D_6\) & 12 & 2 & 6 & \(1/2\) & \(5/3\) & Yes \\
\(S_4\) & 24 & 1 & 5 & \(5/24\) & \(5566/4629\) & No \\
\(A_5\) & 60 & 1 & 5 & \(1/12\) & \(59/55\) & Yes \\
\end{longtable}

The table is reproducible by the exact rational algorithm on admissible
sets in the accompanying Python script, and its integer stationary
certificates are checked by the accompanying Lean program. The six
original AC examples also follow directly from Theorem 5. \(A_5\) is AC:
the centralizers of its nonidentity elements of cycle types double
transposition, 3-cycle and 5-cycle are respectively \(C_2 \times C_2\),
\(C_3\), \(C_5\). There are five conjugacy classes, with the identity
contributing one and the 5-cycles splitting into two.

The reachable counts, including \(G\), are five for \(S_3\), six for
\(A_4\), and fifteen for \(S_4\). These count reachable admissible sets,
not the full lattice of intersections of arbitrary centralizers. For
\(S_4\), the sharp bound is \(23/19 \approx 1.2105\), strictly above
\(5566/4629 \approx 1.2024\). The difference reflects genuinely
history-sensitive compatibility.

\hypertarget{dihedral-family}{%
\subsection{6.3. Dihedral family}\label{dihedral-family}}

Write \(D_n = \langle r, s \mid r^n = s^2 = 1,\ srs = r^{-1} \rangle\),
\(n \geq 3\). A noncentral rotation has centralizer
\(\langle r \rangle\). A reflection has centralizer of order two for odd
\(n\), or the abelian four-element subgroup generated by it and
\(r^{n/2}\) for even \(n\). Hence \(D_n\) is AC. Its center size is one
(odd \(n\)) or two (even \(n\)), and its class count is \((n+3)/2\) or
\(n/2 + 3\), respectively, by pairing inverse noncentral rotations and
counting one or two reflection classes. Theorem 5 yields \[
S(D_n) = \begin{cases}
\dfrac{2(2n-1)}{3(n-1)}, & n \text{ odd}, \\[5pt]
\dfrac{4(n-1)}{3(n-2)}, & n \text{ even}.
\end{cases}
\] Both subsequences converge to \(4/3\) from above. For example
\(S(D_7) = 13/9\) and \(S(D_8) = 14/9\).

\hypertarget{symmetric-groups}{%
\subsection{6.4. Symmetric groups}\label{symmetric-groups}}

For \(S_n\), \(k(S_n) = p(n)\), the partition number, since cycle type
classifies conjugacy. The number of integer partitions is at most the
number \(2^{n-1}\) of ordered compositions for \(n \geq 1\), so
\(c(S_n) = p(n)/n! \to 0\). The coarse bound and \(S(G) > 1\) imply
\(S(S_n) \to 1\).

\hypertarget{extraspecial-p-groups}{%
\subsection{\texorpdfstring{6.5. Extraspecial
\(p\)-groups}{6.5. Extraspecial p-groups}}\label{extraspecial-p-groups}}

For an extraspecial \(p\)-group \(G\), write \(V = G/Z\) for the
symplectic quotient. The orders and dimension are \[
|G| = p^{2m+1}, \quad |Z| = p, \quad \dim V = 2m.
\] \(V\) carries an induced symplectic form \(\omega\), and two
noncentral elements of \(G\) commute if and only if their images in
\(V\) are orthogonal under \(\omega\). The images of a block's
noncentral letters span a totally isotropic subspace \(U \subseteq V\),
and the admissible set is the preimage of \(U^\perp\) in \(G\). The
scheduler state reduces to the isotropic dimension \(r = \dim U\), with
\(r \in \{0, 1, \ldots, m\}\).

From state \(r\), the admissible set has size \(p^{2m-r+1}\), with the
decomposition \[
|\text{admissible}| = \underbrace{p}_{\text{central}} + \underbrace{p^{r+1} - p}_{\text{noncentral in } U} + \underbrace{p^{2m-r+1} - p^{r+1}}_{\text{noncentral in } U^\perp \setminus U}.
\] Central elements and noncentral elements with image in \(U\) leave
the state at \(r\). Noncentral elements with image in
\(U^\perp \setminus U\) advance it to \(r+1\). Let \(E_r\) denote one
plus the expected number of further accepted letters from a state of
isotropic dimension \(r\). Solving the one-step equation gives the
recurrence \[
E_m = \frac{1}{1 - p^{-m}}, \qquad
E_r = \frac{1 + (p^{-r} - p^{r-2m}) E_{r+1}}{1 - p^{r-2m}} \quad (0 \leq r < m).
\] The group \(\mathrm{Sp}(2m, \mathbb{F}_p)\) acts transitively on
\(V \setminus \{0\}\), and scheduler decisions depend only on images in
\(V\), so \(e(g)\) is constant across noncentral \(g\), \(\mu\) is
uniform on \(G \setminus Z\), and \(S(G) = E_1\) (starting from a
noncentral letter places the state at \(r = 1\)). For \(p = 2\),
\(m = 2\) (an extraspecial 2-group of order 32), the recurrence gives
\(E_2 = 4/3\) and \(E_1 = 12/7\). For \(m \geq 2\) the group is non-AC:
the restriction of \(\omega\) to \(g^\perp \subseteq V\) descends to a
nondegenerate form on
\(g^\perp / \langle g \rangle \cong \mathbb{F}_p^{2m-2}\), so \(C(g)\)
is nonabelian.

\hypertarget{discussion-and-further-directions}{%
\section{7. Discussion and further
directions}\label{discussion-and-further-directions}}

The idealized round count isolates the obstruction to contiguous
batching. In an abelian group, every finite nonempty word comprises one
block, giving \(R_n = 1\) and speedup \(n\). In a uniformly sampled
non-abelian group the asymptotic speedup never exceeds two. Neither
observation is a general ceiling for other schedulers or for nonuniform
distributions.

Examples of possible applications are finite-group transformations,
permutations, or abstract compatibility graphs where identical updates
are legitimately allowed in parallel. Sorting networks usually sample a
particular generating set, not uniformly random permutations, and
general quaternion geometry is not restricted to \(Q_8\). Database
transactions and CRDT operations need not be invertible or form groups:
state-based CRDTs use join-semilattices, whereas operation-based CRDT
convergence can rely on commuting concurrent operations
\citep{shapiro2011}. The results do not establish their actual
performance. More general finite compatibility alphabets may be studied
by the same deterministic scheduler and Markov recurrence. The
group-specific Lagrange bound need not survive.

Open directions include:

\begin{itemize}
\tightlist
\item
  Exact formulas for \(S(S_n)\) beyond small \(n\), and \(S(A_n)\)
  beyond \(A_5\).
\item
  Independent verification and Lean formalization of the extraspecial
  \(p\)-group family of Section 6.5.
\item
  Algorithmic compression of the state space of admissible sets beyond
  conjugacy and central quotient reduction, and lower bounds for exact
  computation.
\item
  Comparisons with optimally rearranged schedules under an explicitly
  matched dependence and probability model, including semantics for
  identical letters.
\item
  Nonuniform IID input, replacing \(1/N\) by the letter probabilities,
  and dependent input augmented by sufficient memory of the input
  process. Rationality is conditional on rational transition
  probabilities. Nonuniform inputs with zero probabilities can alter the
  recurrent support.
\item
  Finite monoids and other finite reflexive symmetric compatibility
  relations. Universal letters always have the deletion property,
  whether idempotent or not. Irreducibility and the ceiling require new
  hypotheses.
\item
  Whether additional group invariants control the gap to the sharp
  bound.
\end{itemize}

\hypertarget{reproducibility-and-methodology}{%
\section{8. Reproducibility and
methodology}\label{reproducibility-and-methodology}}

The author used Claude (Anthropic) for drafting, the original Markov
formulation and numerical experiments. GPT-6.2 Sol (OpenAI) contributed
independent mathematical review, the AC-bound and its equality
characterization, the universal ceiling, isoclinism invariance, the
dihedral formula, the extraspecial recurrence, a citation and proof
audit, and the accompanying exact computation and Lean development. The
sharp AC bound and equality criterion, universal ceiling and supporting
lemmas are machine-checked in Lean 4.19.0. The construction of the
stationary law and the infinite-IID convergence theorem are not yet
formalized. The accompanying Lean sources and their README specify which
proofs are machine-checked.

\bibliographystyle{plainnat}
\bibliography{refs.bib}

@techreport{mccloskey2005,
  author = {McCloskey, Liam and Shankar, Alka},
  title = {Approaches to Bin Packing with Clique-Graph Conflicts},
  institution = {University of California, Berkeley, EECS Department},
  number = {UCB/EECS-2005-5},
  year = {2005},
  url = {https://www2.eecs.berkeley.edu/Pubs/TechRpts/2005/5649.html}
}

@article{stadje1990,
  author = {Stadje, Wolfgang},
  title = {Bin-packing problems for a renewal process},
  journal = {Annales de l'IHP Probabilit\'es et Statistiques},
  volume = {26},
  number = {1},
  pages = {207--220},
  year = {1990},
  url = {https://www.numdam.org/item/AIHPB_1990__26_1_207_0/}
}

@article{gustafson1973,
  author = {Gustafson, W. H.},
  title = {What is the probability that two group elements commute?},
  journal = {American Mathematical Monthly},
  volume = {80},
  number = {9},
  pages = {1031--1034},
  year = {1973},
  doi = {10.1080/00029890.1973.11993437}
}

@article{browning2023,
  author = {Browning, Tim},
  title = {Limit points of commuting probabilities of finite groups},
  journal = {Bulletin of the London Mathematical Society},
  volume = {55},
  number = {3},
  pages = {1392--1403},
  year = {2023},
  doi = {10.1112/blms.12799}
}

@misc{sharma2020,
  author = {Sharma, Uday Bhaskar and Singh, Anupam},
  title = {Commuting probability and simultaneous conjugacy classes of commuting tuples in a group},
  year = {2020},
  eprint = {2002.01253},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2002.01253}
}

@article{krob2003,
  author = {Krob, Daniel and Mairesse, Jean and Michos, Ioannis},
  title = {Computing the average parallelism in trace monoids},
  journal = {Discrete Mathematics},
  volume = {273},
  number = {1--3},
  pages = {131--162},
  year = {2003},
  doi = {10.1016/S0012-365X(03)00233-4}
}

@book{diekert1995,
  editor = {Diekert, Volker and Rozenberg, Grzegorz},
  title = {The Book of Traces},
  publisher = {World Scientific},
  year = {1995},
  isbn = {978-981-02-2058-7}
}

@article{dutta2017,
  author = {Dutta, Jutirekha and Nath, Rajat Kanti},
  title = {Spectrum of commuting graphs of some classes of finite groups},
  journal = {Matematika},
  volume = {33},
  number = {1},
  pages = {87--95},
  year = {2017},
  doi = {10.11113/matematika.v33.n1.812}
}

@article{arvind2026,
  author = {Arvind, Vikraman and Cameron, Peter J. and Ma, Jinbao and Maslova, Natalia},
  title = {Aspects of the commuting graph},
  journal = {Journal of Algebra},
  volume = {703},
  pages = {4--64},
  year = {2026},
  doi = {10.1016/j.jalgebra.2025.07.020}
}

@book{norris1997,
  author = {Norris, J. R.},
  title = {Markov Chains},
  publisher = {Cambridge University Press},
  year = {1997},
  doi = {10.1017/CBO9780511810633}
}

@article{heuberger2015,
  author = {Heuberger, Clemens and Kropf, Sara and Wagner, Stephan},
  title = {Variances and covariances in the Central Limit Theorem for the output of a transducer},
  journal = {European Journal of Combinatorics},
  volume = {49},
  pages = {167--187},
  year = {2015},
  doi = {10.1016/j.ejc.2015.03.004}
}

@article{hall1940,
  author = {Hall, Philip},
  title = {The classification of prime-power groups},
  journal = {Journal f\"ur die reine und angewandte Mathematik},
  volume = {182},
  pages = {130--141},
  year = {1940}
}

@inproceedings{shapiro2011,
  author = {Shapiro, Marc and Pregui{\c{c}}a, Nuno and Baquero, Carlos and Zawirski, Marek},
  title = {Conflict-free replicated data types},
  booktitle = {Stabilization, Safety, and Security of Distributed Systems (SSS 2011)},
  series = {Lecture Notes in Computer Science},
  volume = {6976},
  pages = {386--400},
  year = {2011},
  doi = {10.1007/978-3-642-24550-3_29}
}

\end{document}